\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1.04in,vmargin=0.78in]{geometry}
\usepackage{microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Directed Bruhat distances in types A and B},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem*{proposition}{Cycle-local rule}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\negc}{\operatorname{neg}}
\newcommand{\nsp}{\operatorname{nsp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\popcount}{\operatorname{popcount}}

\PaperTitle{Directed Bruhat distances in types \(A\) and \(B\)}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{1 January 2027}

\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(E_A(n)\) and \(E_B(n)\) be the largest shortest-path distances
between comparable elements in the directed Bruhat graphs on ordinary
and signed permutations of degree \(n\). In both types the leading
term is \(\tfrac12 n\log_2 n\), with error \(O(n)\). In type \(A\)
the upper bound \(\tfrac12 n\log_2 n\) is attained at powers of two.
In type \(B\) we obtain the upper bound
\(\tfrac12 n\log_2 n+n\).
We also give a shortest-path construction for signed permutations
satisfying \(v_i\le u_i\) in every coordinate. It proves \(u\le v\)
and realizes the unrestricted reflection length using sign flips
and swaps that negate both entries.
\end{abstract}
\PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} Lean checks the five main statements and the cycle-local proposition, including prefix extension. Source uniqueness is deduced in print from distinct entries. Lean also checks the illustrated moves and distances.
Two author-side builds trusted Lean's kernel and prepared libraries. Formal proofs may differ from print. Results are provisional under these verification limits. No qualified human mathematical examination is documented.}

\section{Introduction}

Throughout, \(n\ge1\). In the directed Bruhat graph an edge \(w\to wt\) is allowed for any
reflection \(t\) with \(\ell(wt)>\ell(w)\), including a reflection
that skips ranks. For comparable \(u\le v\), write \(a(u,v)\) for the
minimum number of edges from \(u\) to \(v\), and write \(a(I)=a(u,v)\)
for \(I=[u,v]\). Let \(E_A(n)\) and \(E_B(n)\) maximize this distance
over the symmetric group \(S_n\) and the group \(B_n\) of signed
permutations, respectively. Here the type \(A\) parameter \(n\) is
the degree of the permutations. For a coordinate \(i\) write
\(S_i(I)=\{w_i:w\in I\}\).

\noindent\textbf{Support bounds.} At a discordance the lower entries increase and the upper ones decrease. Swap this pair at both ends,
giving a new lower word \(U\) and a new upper word \(V\). Assume the pair is clean. If \(U\le V\),
then \(a(I)\le a(U,V)\). Otherwise each shorter interval \([u,V]\) and
\([U,v]\) loses at most one in distance. Cleanliness means each intervening
entry lies outside both swapped value ranges, on the same side in \(u\)
and \(v\). In this second case the two shorter intervals have disjoint supports at both swapped
positions. The parent sum of log sizes exceeds the mean of the two shorter
sums by at least two, paying for the loss in twice the distance.
\par\noindent\textbf{Signed paths.} In type \(B\) we use ordinary swaps. With no clean ordinary discordance,
\(v_i\le u_i\) for all \(i\), so the distance is at most the number of
changed entries. From a current word \(w\) we descend by flips or swaps
negating both entries. In \(w^{-1}u\) each arrow points to the current
position of the absolute target value. The arrow is negative if the two signs differ.
Choose a cycle with a negative arrow. At its largest entry \(x_i=w_i\)
with a negative outgoing arrow, set \(T=-x_i\). Follow the arrows from
the successor of \(i\) through the first negative source, inclusive.
Take the first \(j\) there with \(u_j\ge T\). If \(j=i\), flip \(i\). Otherwise swap \(i,j\) and negate both entries. This adds a positive cycle (sign product \(+1\)). Repeat from the new word until reaching \(u\).

Blanco~\cite{Blanco} studies shortest directed paths in Bruhat intervals.
Hultman~\cite[Theorem~3.2]{Hultman} characterizes upper endpoints
\(v\) for which the directed and unrestricted distances agree for
every \(u\le v\). Woo~\cite{Woo} gives a type \(B\) classification.
Theorem~\ref{thm:coordinate} assumes \(v_i\le u_i\) throughout. Ellenberg, Libedinsky, Plaza, Simental and
Williamson~\cite{ELPSW} construct large dyadic Boolean intervals in
\(S_n\). Klein~\cite[Theorem~A and Corollary~6.1]{Klein}
proves the upper bound \(\lfloor n\log_2 n/2\rfloor\) for the
dimension of Boolean intervals and shows that it is attained at
powers of two. The directed Bruhat graph on a Boolean interval has
only cover edges \cite[proof of Lemma~3.4]{Klein}, so its dimension is also
its directed distance. Thus \(E_A(2^k)\ge k2^{k-1}\) for \(k\ge1\)
already follows from these results. Our upper bound applies to every
interval, using its coordinate supports. The supports can be found
by enumerating words between the endpoint rank arrays.

\begin{theorem}[Type \(A\)]\label{thm:type-a}
Every interval \(I\) in \(S_n\) satisfies
\[
  2a(I)\le \sum_{i=1}^n \log_2 |S_i(I)|.
\]
With \(F(n)=\sum_{j=0}^{n-1}\popcount(j)\), where \(\popcount(j)\)
counts the ones in the binary expansion of \(j\), we have
\[
  \frac n2\log_2 n-n \;\le\; F(n)\;\le\; E_A(n)
   \;\le\; \frac n2\log_2 n.
\]
In particular \(E_A(2^k)=k2^k/2\) for \(k\ge 0\).
\end{theorem}

\begin{theorem}[Coordinatewise shortest paths]\label{thm:coordinate}
Let \(u,v\in B_n\) with \(v_i\le u_i\) for \(1\le i\le n\).
Then \(u\le v\), so \(v\) is higher in Bruhat order and has the smaller entries. Moreover,
\[
  a(u,v)=\ell_T(v^{-1}u)=n-c_+(v^{-1}u),
\]
where \(\ell_T\) is unrestricted reflection length and \(c_+\)
counts the cycles with positive sign product, including positive
singletons. There exists a shortest path using only flips and negating swaps.
\end{theorem}

\begin{theorem}[Type \(B\)]\label{thm:type-b}
For every interval \(I\) in \(B_n\), let \(d(I)\) count the
positions \(i\) with \(|S_i(I)|\ge2\). Then
\[
   2a(I)\le\sum_{i=1}^n\log_2 |S_i(I)|+d(I) .
\]
Consequently
\[
  \frac n2\log_2 n-n\;\le\; E_B(n)
  \;\le\;\frac n2\log_2 n+n.
\]
\end{theorem}

\section{A split that separates coordinate supports}

For an ordinary permutation define \(C_w(r,h)=\#\{i\le r:w_i\le h\}\).
In type \(B\), extend \(w\) by \(w(-i)=-w_i\) to the alphabet
\(-n<\cdots<-1<1<\cdots<n\), and count prefixes in this ordered
alphabet. In either case the rank criterion says that \(u\le v\)
exactly when \(C_u\ge C_v\) entrywise. In type \(B\) this uses the
Bruhat order on the symmetric extensions \cite[Theorems~2.1.5 and~8.1.8]{BB}.
We use \(C_w(P^-,h)\) for the prefix ending just before position \(P\),
allowing the empty prefix.

A pair \(P<Q\) is \emph{discordant} for \((u,v)\) when
\(u(P)<u(Q)\) and \(v(P)>v(Q)\). It is \emph{clean} if at every
intermediate position \(m\) either
\[
  u(m)<u(P),\quad v(m)<v(Q),\qquad\text{or}\qquad
  u(m)>u(Q),\quad v(m)>v(P).
\]
In type \(A\) we use arbitrary pairs. In type \(B\) we use ordinary
swaps at \(0<P<Q\) and flips at the pair \((-k,k)\). An ordinary
swap in the signed alphabet also swaps the mirror pair.

\begin{lemma}\label{lem:split}
Let \(u<v\), and let \(t\) be a reflection from one of the clean
discordant pairs just specified. Put \(U=ut\) and \(V=vt\). Then
\(u\to U\le v\), \(u\le V\to v\), and
\begin{equation}\label{eq:distance-split}
   a(u,v)=\min\{a(U,V),\,1+a(u,V)\},
   \qquad a(U,V)=+\infty\ \text{if }U\nleq V .
\end{equation}
If \(U\nleq V\), let \(J=[u,V]\) and \(K=[U,v]\). For an ordinary
swap, the supports of \(J\) and \(K\) are disjoint at both swapped
positions. For a flip, the two supports at the flipped position
have opposite signs.
\end{lemma}

\begin{proof} We transport the simple step, then separate supports at \(P,Q\) using a shared threshold.
\noindent\textbf{Simple reflections.}
Let \(s\) be an adjacent swap or the first sign flip in type \(B\).
A word \(x\) is an ascent for \(s\) if \(x\to xs\) and a descent
if \(xs\to x\). Right multiplication by \(s\) sends an edge labelled
\(t\) to one labelled \(sts\). It preserves the direction except
when \(t=s\). Indeed, relabelling adjacent positions preserves the
order of every other pair. In type \(B\), the direction tests follow
from \(\ell(w)=\inv(w)+\negc(w)+\nsp(w)\) on the positive window.
Here \(\negc\) counts negative entries and \(\nsp\) counts pairs
with negative sum. The symmetric extension has inversion count
\(2\inv(w)+2\nsp(w)+\negc(w)=2\ell(w)-\negc(w)\).
An ordinary or negating swap exchanges two disjoint pairs in
the extension. Both inversion changes have the same direction by
symmetry. A flip exchanges one pair. In each case the change of the
negative count has the same weak direction, so the sign of
\(2\Delta\ell=\Delta\inv(\text{extension})+\Delta\negc\) follows.
The flip and
negating-swap tests depend only on a sign or a sum. For the first sign flip,
a swap of \(1,j\) becomes a negating swap and conversely. The ascent
tests \(x_1<x_j\) and \(x_1+x_j>0\) become
\(-x_1+x_j>0\) and \(-x_1<x_j\), respectively.

\noindent\textbf{One simple edge.} A shortest path uses at most one \(s\)-edge. Between two successive
occurrences \(p\to ps\) and \(q\to qs\), multiply the segment from
\(ps\) to \(q\) by \(s\). This takes \(p\) to \(qs\) and saves two edges.
\par\noindent\textbf{Equal statuses.} With equal endpoint statuses, translate a
shortest path by \(s\) throughout if it has no \(s\)-edge. Otherwise
drop \(p\to ps\). The prefix ends at \(p\) and the suffix starts at \(ps\).
\[
\begin{array}{c|cc}
\text{Statuses of }x,y & \text{Translate by }s & \text{Add}\\ \hline
\text{both ascents}&\text{prefix}&y\to ys\\
\text{both descents}&\text{suffix}&xs\to x
\end{array}\]
For ascents the translated prefix ends at \(ps\), where it joins
the original suffix. For descents the translated suffix starts at \(p\),
where it joins the original prefix. Applying the construction in both
directions preserves comparability and distance.
\par\noindent\textbf{Opposite statuses.} Let \(u\) be an ascent and \(v\) a descent, with \(U=us,\ V=vs\).
A shortest path without an \(s\)-edge gives a path from
\(U\) to \(V\) of the same length. The edges \(u\to U\) and \(V\to v\)
supply the two comparisons. With an \(s\)-edge, drop it and translate
either the prefix to get \(U\) to \(v\) or the suffix to get \(u\) to \(V\).
Each path is one edge shorter. Both cases give the lower bound in
\eqref{eq:distance-split}. Conversely append \(V\to v\) to a path
from \(u\) to \(V\).
Take a shortest path from \(U\) to \(V\), if one exists. Here
\(U\) is a descent and \(V\) an ascent for \(s\). If the path
has no \(s\)-edge, multiply the whole path by \(s\). Otherwise
write its unique such edge as \(p\to ps\). Multiplying the
prefix by \(s\) gives a path from \(u\) to \(ps\). Omit the
edge \(p\to ps\), keep the suffix from \(ps\) to \(V\) and
append \(V\to v\). The omitted and appended edges cancel in
the length count. The splice is
\[
 U\to\cdots\to p\to ps\to\cdots\to V
 \quad\longmapsto\quad
 u\to\cdots\to ps\to\cdots\to V\to v .
\]
Only the prefix ending at \(p\) is translated. A segment of
length zero contributes no edges. This proves the recurrence.
The classical route uses lifting and \(R\)-polynomials
\cite[Sections~2.2 and~5.1]{BB} and their order of vanishing at
\(1\) \cite[Lemma~4.6 and Theorem~4.7]{Kobayashi}.

\noindent\textbf{Ordinary clean pairs.} Move the entry at \(Q\) left to \(P+1\)
by adjacent swaps. At a crossing with the original position \(m\),
the stationary entries are \(u(m)=U(m)\) and \(v(m)=V(m)\).
The moving entries in \(u,v,U,V\) are respectively \(u(Q),v(Q),u(P),v(P)\).
Cleanliness gives the two rows below.
\[
\begin{array}{c|cc|c}
 & \text{In }u,U & \text{In }v,V & \text{Status in all four}\\ \hline
\text{low}  & u(m)<u(P)<u(Q) & v(m)<v(Q)<v(P) & \text{ascent}\\
\text{high} & u(P)<u(Q)<u(m) & v(Q)<v(P)<v(m) & \text{descent}
\end{array}
\]
Each shift preserves comparability and
distance for \((u,v)\), \((U,V)\), \((u,V)\), \((U,v)\) by equal status. Position \(P\)
stays fixed. At the end the swap is simple with opposite statuses in
\(u,v\), so the comparisons and recurrence transport back.
For \(u=132,v=231\), moving the clean pair \(1,3\) past 3 takes
\(u,v,U,V\) from \(132,231,231,132\) to \(123,213,213,123\).
The distance stays one, the mixed pairs stay equal and \(U>V\).
\par\noindent\textbf{Clean flips.} The flip branch gives a separate distance
recurrence and a sign test for the two child supports. The induction for
Theorem~\ref{thm:type-b} uses the ordinary branch alone. For a clean flip at \(k\), move the entry at positive position \(k\)
left to position~1. For \(0<m<k\), cleanliness on \((-k,k)\) gives
either \(u(m)<-u(k)\) and \(v(m)<v(k)\), or \(u(m)>u(k)\) and
\(v(m)>-v(k)\). Thus each crossed entry lies below both signs
in both words or above both signs in both words. The same
four pairs again have common status at each shift. The shifted
reflection is the simple flip at position~1, so simple lifting
and the distance recurrence transport back.

\noindent\textbf{Separation at a single threshold.} If \(U\le V\),
both children contain \([U,V]\), so their supports intersect at
every position. For example, swapping positions 1 and 2 for
\(u=123,\ v=321\) gives \(U=213\le V=231\).
Now suppose \(U\nleq V\). In the rank arrays write
\(C_U=C_u-\alpha\) and \(C_V=C_v+\beta\), where \(\alpha,\beta\) are indicators
of the swap rectangles, including their mirrors for signed ordinary
swaps. The row ranges of an ordinary signed swap and its mirror
are disjoint. For a single swap at \(P<Q\) (a flip has \(P=-k,\ Q=k\)) the rectangles are
\[
 [P,Q)\times[u(P),u(Q)),\qquad
 [P,Q)\times[v(Q),v(P)).
\]
At each row and threshold put \(\Delta=C_u-C_v\). The comparisons
\(U\le v\) and \(u\le V\) give the two bounds
\[
 C_U\ge C_v\ \Longleftrightarrow\ \Delta\ge\alpha,\qquad
 C_u\ge C_V\ \Longleftrightarrow\ \Delta\ge\beta .
\]
Thus \(\Delta\ge\max(\alpha,\beta)\). At a witness to \(U\nleq V\)
we have \(C_U<C_V\), so \(\Delta<\alpha+\beta\).
\emph{Both rectangles must contain the witness.}
Since the indicators are binary and \(\Delta\) is integral, all three
values are one. For a signed ordinary swap we can take the witness
in the positive half. In
the signed alphabet, write \(r\) for the prefix length
(\(0\le r\le 2n\)) and \(h\) for the index of the threshold
(\(1\le h\le 2n\)). (Index zero denotes a threshold below all entries.)
Central symmetry gives
\(C_w(r,h)=r+h-2n+C_w(2n-r,2n-h)\). The common term cancels in differences,
so a witness in the negative-row rectangle gives one in the positive-row rectangle.
Return to position and value labels. Row \(P\) means the prefix ending at \(P\), and similarly for \(Q\). The mirror contributes nothing at \(P^-,P,Q^-,Q\).

Now \(h\) denotes the threshold value itself. It belongs to both ranges,
so at \(P\) the indicators for \(u,v\) are \(1,0\), and at \(Q\)
they are \(0,1\). At intermediate positions they agree by cleanliness.
Thus \(\Delta\) rises by one at \(P\), stays constant until \(Q\)
and falls by one there. Its value on the middle rows is one by
the witness, so it vanishes on the outer rows. Write \(b=C_v(r,h)\)
separately at each row \(r\).
\[
\begin{array}{c|cc|cccc}
r & \alpha & \beta & C_u & C_v & C_U & C_V\\ \hline
P^- &0&0&b&b&b&b\\
P   &1&1&b+1&b&b&b+1\\
Q^- &1&1&b+1&b&b&b+1\\
Q   &0&0&b&b&b&b
\end{array}
\]
For adjacent positions the middle rows coincide. The columns of \(u,V\)
agree throughout this table, as do those of \(U,v\). The rank criterion
places each intermediate count between those of its two endpoints.
At \(P\), \(v(P)>h\) fixes \(b\). Both endpoints of \(J\) count \(b\) at \(P^-\) and \(b+1\) at \(P\). Every intermediate word has these counts, forcing a new entry at most \(h\). The count in \(K\) stays fixed.
At \(Q\), \(v(Q)\le h\) raises \(b\) by one. Only the count in \(K\) rises.
The indicators at \(P,Q\) are \(1,0\) in \(J\) and \(0,1\) in \(K\). Equivalently,
\[
  w(P)\le h<w(Q)\quad(w\in J),
  \qquad
  w(Q)\le h<w(P)\quad(w\in K).
\]
For an ordinary swap these are the two asserted separations.
For example, swap positions 2 and 3 for \(u=123,\ v=231\).
Then \(U=132\nleq V=213\), with \(J=\{123,213\}\) and
\(K=\{132,231\}\). At \(h=2\) the supports at position 2 are
\(\{1,2\}\) and \(\{3\}\), respectively. At position 3 they reverse.
For \((P,Q)=(-k,k)\), the two conditions force \(w(k)>0\) on
\(J\) and \(w(k)<0\) on \(K\), since \(w(-k)=-w(k)\).
\end{proof}

\section{Proof of the type A theorem}

Whenever a discordant ordinary pair exists, one of minimum gap is
clean. Indeed, for an intermediate position \(m\), the absence of
a shorter discordance gives \(v(m)>v(P)\) if \(u(m)>u(P)\), and
\(v(m)<v(Q)\) if \(u(m)<u(Q)\). Both conclusions cannot hold, so the
intermediate entries lie on the corresponding outside sides.
In \(S_n\) such a discordance exists whenever \(u<v\), because
\(\inv(v)>\inv(u)\). The minimum gap makes the pair inversion-minimal,
since any discordance in a proper subinterval of \([P,Q]\) would
have a smaller gap. For this choice, Tsukerman and Williams give
generalized lifting and the \(R\)-polynomial recurrence
\cite[Definition~3.2, Theorem~3.3 and Proposition~5.3]{TW}.

Induct on the length gap of \(I\), with the singleton case immediate.
If \(U\le V\), the shorter contained interval \([U,V]\) has
\(a(U,V)\ge a(I)\) by \eqref{eq:distance-split}. Its supports
are contained in those of \(I\). In the other case the two shorter
children \(J,K\) satisfy \(a(J),a(K)\ge a(I)-1\) by appending
\(V\to v\) or prepending \(u\to U\). At every coordinate the
parent support contains both child supports. At the two separated
positions its size is at least their sum, and
\(\log_2(b+c)\ge1+\tfrac12(\log_2 b+\log_2 c)\).
Thus the parent sum of log-support sizes exceeds the average
child sum by at least two. Averaging the child bounds proves the
first assertion of Theorem~\ref{thm:type-a}. Since no support has
more than \(n\) values, we get \(E_A(n)\le n\log_2 n/2\).

For the lower bound put \(b=\lfloor n/2\rfloor\) and use two
consecutive blocks of positions of lengths \(n-b,b\). Partition
the ordered values into \(b\) consecutive pairs and, if \(n\) is
odd, a final singleton. Put one value from each pair in each
block and the singleton in the first block. Choose the order
of the value groups in the two blocks independently. In each
pair choose which of its values is in the first block. These
choices uniquely specify the word. Take endpoint choices
at distance \(E_A(n-b)\) and \(E_A(b)\) for the two block orders.
In every pair put the smaller value in the first block at the
lower endpoint and the larger there at the upper endpoint.
Each change of a block order lifts to a swap within that block.
The consecutive groups preserve the direction of the swap.
Each pair choice lifts to a swap of its two values across the boundary.
Thus the endpoints are comparable.

For each \(1\le j\le b\), the endpoints tie at the block boundary
and threshold \(2j\). The rank criterion therefore gives every
intermediate word \(w\) the count
\[
 \#\{i\le n-b:w_i\le 2j\}=j .
\]
Successive differences force one member of each pair in each block.
In odd degree the singleton must therefore stay in the first block.
A cross-block swap of different groups would break a tied count.
Every edge changes exactly one coordinate: the first block order,
the second block order, or a single pair choice. Within a block the
projection preserves direction because groups are consecutive.
Across blocks the swap exchanges the two members of a pair.
The costs add, giving
\[
  E_A(n)\ge E_A(n-b)+E_A(b)+b \qquad (n\ge2).
\]
For pairs \(\{1,2\},\{3,4\}\) the endpoints reverse both group
orders and both pair choices. A shortest path is
\[
  1324\to3124\to3142\to4132\to4231.
\]
The first two moves reverse orders and the last two exchange pair choices.
The tied counts force all four changes.

The digital sum \(F\) satisfies the same recurrence with equality
by pairing even and odd indices, and \(F(1)=0\). For
\(k=\lfloor\log_2 n\rfloor\), bit \(j\) contributes at least
\(n/2-2^{j-1}\) ones for \(0\le j\le k\), by its alternating
zero and one runs. The same per-bit estimate for the first
\(s\) bits gives \(2F(n)\ge sn-(2^s-1)\) for \(0\le s\le k+1\).
Summing through bit \(k\) gives at least
\((k+1)n/2-2^k+1/2\). Since \(2^k\le n\) and
\(k+1>\log_2 n\), we obtain \(F(n)\ge n\log_2(n)/2-n\).
For \(n=2^k\) the \(k\) lower bits each contribute \(n/2\),
which gives the asserted equality.

\section{Shortest paths for signed words}\label{sec:signed}

By Lemma~\ref{lem:split}'s length calculation, descent flips a negative
entry, negates and swaps a pair with \(x_i+x_j<0\), or swaps an
ordinary inversion. We use the usual order on signed values.

\begin{proof}[Proof of Theorem~\ref{thm:coordinate}]
\textbf{Choice.} Descend from \(v\) to \(u\), preserving \(x_k\le y_k\)
for current entries \(x_k=w_k\) and targets \(y_k=u_k\).
Write \(\pi=w^{-1}u\) as \(\pi(k)=\varepsilon_k p(k)\), where \(p\)
is an ordinary permutation and \(y_k=\varepsilon_k x_{p(k)}\).
The arrow \(k\to p(k)\) has sign \(\varepsilon_k\) and locates \(|y_k|\).
A negative source starts a negative arrow. Multiply the signs around
each cycle.

If \(\pi\ne 1\), there is a negative arrow. Indeed, an all-positive
cycle of length greater than one would give strict increases of the
\(x\)-entries around the cycle. Choose any cycle with a negative arrow
and maximize \(x_i\) among its negative sources. Put \(T=-x_i\).
A positive arrow leads to a larger entry, so the maximum on this
cycle is a negative source.
\par\noindent\textbf{Crossing.} Start at \(p(i)\) and follow the cycle
up to and including the first negative source
\(r\). Call this list of positions a run. The \(x\)-entries increase
along its positive arrows. Its first entry satisfies \(x_{p(i)}<T\) because
\(x_i\le -x_{p(i)}\). Equality would force two absolute values to
agree, or a zero entry if \(p(i)=i\).
\emph{The key comparison is \(y_r\ge T\).} Follow positive arrows
from \(p(r)\) to the next negative source \(b\) on this cycle, possibly \(p(r)\)
itself. The entries increase along these arrows. \emph{This is the only use of maximality: \(x_b\le x_i\) in this cycle, with \(b=i\) allowed.} Hence
\[
 y_r=-x_{p(r)}\ge -x_b\ge -x_i=T .\]
Choose the first position \(j\) in the run with \(y_j\ge T\).
Every earlier position has a positive outgoing arrow and target below \(T\).
The selected position \(j\) has \(x_j<T\). At \(j=p(i)\) this is
the initial strict bound. Otherwise the preceding positive arrow
\(q\to j\) gives \(x_j=y_q<T\).
\par\noindent\textbf{Move.} If \(j=i\), the cycle has exactly one negative arrow. Flip \(i\).
The move descends because \(x_i<T=-x_i\), respects \(T\le y_i\),
and makes the cycle positive.

If \(j\ne i\), negate and swap \(i,j\). The move descends because
\(x_i+x_j<0\), and the two new coordinates satisfy
\[
  -x_j\le -x_{p(i)}=y_i,\qquad -x_i=T\le y_j .
\]
Here the first inequality uses the increasing \(x\)-entries on
the run.
\par\noindent\textbf{Cycle count.} The reflection \(t\) replaces \(\pi\) by \(t\pi\), since \((wt)^{-1}u=t w^{-1}u\).
Write \(\operatorname{pred}=p^{-1}\). The two arcs are
\[
 i\to\cdots\to\operatorname{pred}(j),\qquad
 j\to\cdots\to\operatorname{pred}(i).
\]
The arrows closing these arcs now end at \(i\) and \(j\),
respectively, and both signs reverse. The first arc together
with its old arrow into \(j\) had exactly one negative arrow.
The new first cycle is positive. The second cycle retains the
total product.
Each step adds one positive cycle. At \(c_+(\pi)=n\) all cycles are
positive singletons, so \(w=u\). Reversing proves comparability in
\(n-c_+(v^{-1}u)\) steps. Reversal and left translation by \(v^{-1}\)
identify unrestricted paths with reflection factorizations of
\(v^{-1}u\). Reflections are involutions and \((v^{-1}w)t=v^{-1}(wt)\).
\par\noindent\textbf{Lower bound.} Use signed permutation matrices.
A fixed vector has one free coefficient per positive cycle and
vanishes on each negative cycle, by propagation around the cycle.
Thus \(\rank(\mathrm{Id}-\pi)=n-c_+(\pi)\). Each reflection has rank one for
\(\mathrm{Id}-t\), and \(\mathrm{Id}-XY=(\mathrm{Id}-X)+X(\mathrm{Id}-Y)\) gives subadditivity of this rank.
The reflection length is at least the length we attained.\qedhere
\end{proof}

\newpage\enlargethispage{2\baselineskip}
\noindent Under Theorem~\ref{thm:coordinate}, start at \(v\). Until reaching \(u\), choose any cycle with a negative arrow. Distinct entries fix its maximal negative source. Use the first crossing. A \emph{legal prefix} is any finite sequence of such moves, possibly empty. A bounded descent need not qualify. A trace is complete at \(u\).
\begin{proposition}
For the selected source the first hit is unique.
Every legal prefix extends to a complete trace without changing its history.
Every complete trace is shortest in both graphs and has length \(n-c_+(v^{-1}u)\).
\end{proposition}

\begin{proof} Strict increases exclude an all-positive nontrivial cycle.
Maximality within the chosen cycle guarantees a crossing.
The crossing and cycle cut preserve the bounds and add a positive cycle.
Thus a prefix ending away from \(u\) admits another step.
Repeating this construction preserves its choices.
The nonnegative integer \(n-c_+\) drops by one and vanishes exactly at
\(u\). This proves termination and the claimed length.
The lower bound applies to every choice.
\end{proof}

A negative source can fail. For \(v=(1,-2,-3)\) and
\(u=(2,3,-1)\) the arrows \(1\to2\), \(2\to3\), \(3\to1\) are negative.
From 3 the run consists only of 1, with target \(2<3=T\). The search fails.
From 2 it consists only of 3, with target \(-1<2=T\). Only source 1 succeeds.
Flipping 2 gives \((1,2,-3)\), a shortest first step outside the rule. Length falls from 8 to 5 and distance to \(u\) from three to two. Flipping 3 or negating and swapping 3 with 2 gives 3 or 2 at position 3, above
\(u_3=-1\). A negating swap with 1 gives 3 at position 1, above \(u_1=2\).
The ordinary swap of 2 and 3 descends within bounds to \((1,-3,-2)\).
It adds a positive cycle and starts a shortest path outside the rule,
reducing the distance from three to two.
Flip 2 to get \((1,3,-2)\), then negate and swap 1 and 3.
From \(v\) itself, the maximal source 1 first hits 2, giving \((2,-1,-3)\).

A bounded descent can lose a positive cycle.
For \(v=(-2,-1)\) and \(u=(1,2)\) both arrows are negative.
The rule takes \((i,j)=(2,1)\) and reaches \(u\) by a negating swap.
Flipping 2 gives \((-2,1)\le u\) coordinatewise.
Length falls from 3 to 2,
but \(c_+\) falls from 1 to 0.

In \(B_2\), take
\(u=(-1,2)\) and \(v=(-2,-1)\). The descending
path is \((-2,-1)\to(-2,1)\to(-1,2)\). The flip precedes a
negating swap of a pair of sum \(-1\). The negative cycle becomes a positive two-cycle, then two positive singletons.
\par\smallskip
{\small\centering
\textbf{Searches in the preceding examples.} Visits give position and target through the first hit, inclusive.\par
\smallskip
\begin{tabular}{@{}l c c r l l@{}}
Example & Arrows & Source & \(T\) & Visits & First hit \\ \hline
Three letters & \((-2,-3,-1)\)&1&\(-1\)&\(2:3\)&2 (strict)\\
Three letters & \((-2,-3,-1)\)&3&3&\(1:2\)&none\\
Losing flip & \((-2,-1)\)&2&1&\(1:1\)&1 (equality)\\
\(B_2\), flip & \((2,-1)\)&2&1&\(1:-1,\ 2:2\)&2 (strict)\\
\(B_2\), swap & \((-2,-1)\)&2&\(-1\)&\(1:-1\)&1 (equality)
\end{tabular}\par}
\smallskip

\par\noindent Take \(u=(2,4,1,-3)\) and \(v=(1,2,-3,-4)\).
Initially \(\pi=(2,-4,1,3)\) is a single negative cycle. The
negative source \(i=2\) gives \(T=-2\). Follow the
positive arrow \(4\to3\), with \(y_4=-3<T\le y_3=1\).
Thus \(j=3\). Position 1 is too late.
There \(x_1=1>-2\), so negating and swapping 2 with 1 would
increase length from 12 to 15. After the first legal swap the relative word is
\((-3,-4,1,-2)\). We continue in the cycle on positions \(1,3\),
where \(1\) is the only negative source. The global maximum would
select position \(2\) instead. Visits through the hit have
targets in parentheses.
\[
\begin{array}{c|r|l|c}
i&T&\text{positions and targets}&j\\ \hline
2&-2&4\,(-3),\ 3\,(1)&3\ (strict)\\
1&-1&3\,(1)&3\ (strict)\\
2&-3&4\,(-3)&4\ (equality)\\
3& 1&3\,(1)&3\ (equality)
\end{array}
\]
Three negating swaps and a flip suffice. The initial negative cycle makes length four optimal.
\nopagebreak
\nopagebreak
\[
\begin{aligned}
(1,2,-3,-4)&\to(1,3,-2,-4)\to(2,3,-1,-4)\\
 &\to(2,4,-1,-3)\to(2,4,1,-3).
\end{aligned}
\]

\newpage
\begin{corollary}\label{cor:inclusion}
Suppose every ordinary inversion of \(v\) is one of \(u\) in \(B_n\).
Here an ordinary inversion is a pair of positive positions
\(i<j\) with \(w_i>w_j\). Then \(u\le v\) if and only if \(v_i\le u_i\)
for all \(i\). When comparable, their directed distance equals
their unrestricted reflection length and is at most
\(\#\{i:u_i\ne v_i\}\).
\end{corollary}

\begin{proof}
Along any descending edge the number of entries at least a fixed
threshold in any positive-position suffix weakly increases.
A descending flip or negating swap raises every entry it touches.
An ordinary descending swap moves the larger entry later. Suppose \(u\le v\)
yet \(v_i>u_i\). Set the threshold to \(v_i\) and take the suffix
starting at \(i\). Every qualifying \(u_j\) has \(j>i\) and
\(v_j\ge v_i\), since \(v_j<v_i\) would make \((i,j)\) an ordinary inversion of \(v\), hence of \(u\), forcing \(u_j<u_i\).
The suffix of \(v\) also qualifies at \(i\), contradicting the
suffix count inequality. The converse and distance formula follow
from Theorem~\ref{thm:coordinate}. Each common position is a
positive singleton of \(v^{-1}u\), giving the last bound.
\end{proof}

\section{Proof of the type B theorem}

Put \(\Psi(I)=\sum_i\log_2|S_i(I)|\). Both \(\Psi\) and \(d\)
are monotone under interval inclusion. We induct on the length gap,
with both sides zero for a singleton.

Suppose there is no clean ordinary pair on positive positions.
Any ordinary discordance would give a clean one of minimum gap
by the type \(A\) argument. Thus every ordinary inversion of the
upper word is an inversion of the lower word.
Corollary~\ref{cor:inclusion} gives \(a(I)\le m\), where \(m\)
counts the positions at which the endpoints differ. Each such
position contributes at least one to \(\Psi(I)\) and one to
\(d(I)\). Hence \(2a(I)\le2m\le\Psi(I)+d(I)\). This case
includes intervals with clean flips.

Otherwise apply Lemma~\ref{lem:split} to a clean ordinary pair.
If \(U\le V\), then \(a(I)\le a(U,V)\) by
\eqref{eq:distance-split}. The interval \([U,V]\) is shorter
and contained in \(I\), so induction and monotonicity suffice.

If \(U\not\le V\), the two shorter intervals \(J,K\) have
disjoint supports at both swapped positions. The same
arithmetic--geometric mean estimate as in type \(A\) gives
\(\Psi(I)\ge2+(\Psi(J)+\Psi(K))/2\). Also
\(d(J),d(K)\le d(I)\). The gain of two comes from \(\Psi\)
alone. Here monotonicity of \(d\) suffices.
Each child distance is at least \(a(I)-1\). Applying induction to
both children gives

\[
 2a(I)-2\le a(J)+a(K)
 \le \frac{\Psi(J)+d(J)+\Psi(K)+d(K)}2
 \le \Psi(I)+d(I)-2 .
\]
This proves the interval bound. Since \(|S_i(I)|\le2n\) and
\(d(I)\le n\), we get \(2a(I)\le n\log_2 n+2n\).

For positive endpoints, the first \(n\) positions of both
symmetric extensions contain only negative entries. At threshold
\(-1\) their prefix counts there equal \(n\). The rank inequalities
force the same count for every intermediate word, so its positive
window has only positive entries. Equivalently, the subword
criterion \cite[Theorem~2.2.2]{BB} confines the interval to the
standard parabolic subgroup generated by adjacent swaps.
A flip or negating swap would introduce negative entries, so only
ordinary transpositions occur on these paths. Thus these intervals preserve directed
distance and \(E_B(n)\ge E_A(n)\). Theorem~\ref{thm:type-a}
supplies the lower bound.

\section{Scope, further extensions, and assurance}\label{sec:scope}

\subsection*{Scope and further directions}

For a pair covered by Theorem~\ref{thm:coordinate} outside Woo's
upper-endpoint classification, take \(u=(-1,2,3)\) and
\(v=(-3,2,-1)\). The reverse path
\((-3,2,-1)\to(-3,2,1)\to(-1,2,3)\) has optimal length two.
A direct calculation independent of Woo's classification gives
the following contrast. For the same \(v\), the lower word \((2,1,3)\) gives directed
distance four and unrestricted reflection distance two. Woo lists
this pair as \(426153\) above \(132546\) in the ordered alphabet
\cite[Figure~3]{Woo}.
See \texttt{Cox.exampleB3} and \texttt{checks/check\_split.py}. Thus equality fails for some lower endpoint of \(v\).

Let \(\sigma(I)\) count the positions whose supports contain both
signs. The pointwise question is whether \(2a(I)\le\Psi(I)+\sigma(I)\)
holds on all intervals. Such a position has at least two values, so
\(\sigma(I)\le d(I)\). The asymptotic bounds leave the exact maxima
undetermined in general.

\section*{Assurance and Verification}

The AI Assisted Mathematical Research Public Release Standard
(AIM-R), version~2.6, editorial edition~2 \cite{AIMR}, is the author's
published research and verification protocol. The five main results and the cycle-local proposition remain
provisional candidates. See \texttt{ASSURANCE.md} in the support ZIP.
Lean verifies the graph correspondence and direct path recurrence.
For Theorem~2 it uses fixed-coordinate pivots in place of matrix rank.
Left translation and reversal identify the unrestricted distance with
the reflection length of \(v^{-1}u\). Lean proves that every legal
prefix extends to a complete trace retaining all its choices and words.
It derives the step certificates from the rule. Every complete trace
has the stated length and is shortest in both graphs. Lean checks the eight successful
crossings in the page 7 tables: one in the three-letter example, one in the losing-flip
example, two in the rank-two path and four in degree four. It also proves
that sources 2 and 3 have no first crossing and checks the negative arrows
and bound violations. The flip at 2 starts a shortest path outside the rule.
The ordinary swap starts another such path. Lean checks the two further
first hits and the ordinary transport distances. See also \texttt{checks/check\_examples.py}.

For the digital sum Lean uses \(kn+1\le2F(n)+2^k\) for \(2^k\le n\), which follows
from the printed estimate. The exact statements are in the map.
We follow the author's readability guide~\cite{Readability}. The
comparison covers the cited works and selected indexed records.
The removed record \emph{Boolean structure and defect in Bruhat intervals}
(\href{https://doi.org/10.5281/zenodo.24669838}{doi:10.5281/zenodo.24669838})
is available only through its abstract.
Priority remains unresolved.

\subsection*{Reproducibility and supporting material}

The support ZIP for Version 1 contains the
\href{Directed_Bruhat_distances_in_types_A_and_B_V1_support.zip}{\underline{Theorem and hypothesis map}}
at \texttt{lean/ClaimMap.md} and the
\href{Directed_Bruhat_distances_in_types_A_and_B_V1_support.zip}{\underline{Lean rebuild instructions}}
at \texttt{lean/REBUILD.md}. The \emph{Verification and Reproducibility
Report} is at \texttt{report/verification.pdf}. The archive includes
the complete project sources, proof records and finite checks.
Keep the PDF and ZIP together for these links. Open the named
paths inside the archive.

\subsection*{Tools and computational resources}

Two author-side builds of the .30 project with Lean~4.19.0 on separate hosts gave matching
objects and audits for all 49 modules. Separate replays used Lean's own kernel.
All 170 pinned inputs are unchanged in Version 1.

The compiler, kernel and prepared libraries are trusted. The audited
mathematics uses only the three standard axioms. The report gives the finite test ranges.

\section*{AI Assistance}

GPT, Claude and Codex contributed to the proofs. GPT and Codex
formalized the results. Codex prepared the text and formalized the
illustrations and the prefix extension. Exact model versions are unavailable for some roles.
A fresh Claude session reconstructed the signed theorem with cues from the brief and checked the .30 support without running Lean.

The author directed the work and retains responsibility.

\newpage\section*{Reuse and declarations}

The author offers the original material under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.
Cited works and third-party software retain their own terms.

\section*{Comments and Corrections}

Comments, questions and suggested corrections are welcome through
the research feedback form \url{https://tally.so/r/XxVr7O}.
Please include the edition and the relevant statement or page.
Released editions will be preserved and substantive corrections linked
to the affected version.

\end{document}